\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,geometry}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\F}{\mathbb{F}}\newcommand{\SL}{\mathrm{SL}}
\title{A spectral gap modulo square-free polynomials\\ for the continued-fraction semigroup of $\SL_2(\F_2[T])$}
\author{David Niedbala Giraudin\\ \small Independent researcher, France\\ \small ORCID 0009-0009-1526-1178}
\date{28 December 2026}
\begin{document}\maketitle
\begin{abstract}
Let $A=\F_2[T]$ and $M_c=\left(\begin{smallmatrix}c&1\\1&0\end{smallmatrix}\right)$ for the six polynomials $c$ of degree $1$ or $2$; products of these matrices are the matrices of continued fractions with partial quotients of degree at most two. For square-free $Q$ prime to $T(T+1)$ let $G_Q=\prod_{P\mid Q}\SL_2(A/P)$. We prove a uniform spectral gap: there are absolute constants $\eta>0$ and $C$ such that for every such $Q$, every irreducible representation $\beta$ of $G_Q$ non-trivial on every factor, and every $d\ge1$, the sum of $\beta(M_w)$ over the words $w$ of degree $d$ has norm at most $C|G_Q|^{1/10}(1+\eta)^{-d}$ times the number of words. No condition is imposed on the degrees of the prime factors of $Q$. As a corollary we obtain the main term of the sums $\sum_w(-1)^{\operatorname{res}(aK(w)/Q)}$ over continuants, with an error term exponentially small compared with the number of words. The proof combines the non-concentration theorem of a previous note (hexagon:2612.10268) with a flattening theorem in products of groups $\SL_2(\F_{2^L})$, which we prove along the lines of Varj\'u's work on square-free moduli; the products allowed here may contain many isomorphic factors, and the statement on approximate homomorphisms needed for the proof is proved directly. Nothing in this note has been checked by a third party, and prior art has only been searched in a targeted way.
\end{abstract}

\section{Statements}
\subsection{Notation}
$A=\F_2[T]$, $|x|=2^{\deg x}$. A \emph{letter} is a polynomial of degree $1$ or $2$; a \emph{word} $w=c_1\cdots c_r$ has degree $\deg w=\sum\deg c_i$ and matrix $M_w=M_{c_1}\cdots M_{c_r}\in\SL_2(A)$, whose upper left entry is the continuant $K(w)$, monic of degree $\deg w$. $W_\ell$ is the set of words of degree $\ell$ and $F_\ell=|W_\ell|$; with $\varphi_0=(1+\sqrt5)/2$ and $z_0=1/(2\varphi_0)$ one has $2^\ell\varphi_0^{\ell-1}\le F_\ell\le z_0^{-\ell}$ \cite[(1)]{E}. Since $2z_0+4z_0^2=1$, $\mu=\sum_cz_0^{\deg c}\delta_{M_c}$ (sum over the six letters) is a probability measure on $\SL_2(A)$, and $\mu^{(n)}$ is the law of $M_w$ for a word of $n$ letters weighted by $z_0^{\deg w}$. For $Q\in A$ square-free and prime to $T(T+1)$, $G_Q=\prod_{P\mid Q}\SL_2(A/P)$ and $\mu_Q$ is the image of $\mu$; each factor is $\SL_2(\F_q)$ with $q=|P|\ge4$ even, a non-abelian simple group. For $x\in\F_2((1/T))$, $\operatorname{res}(x)$ is the coefficient of $T^{-1}$.

\subsection{Results}
\begin{theorem}[spectral gap modulo square-free polynomials]\label{gap} There are absolute constants $\eta>0$ and $C$ such that, for every square-free $Q$ of positive degree prime to $T(T+1)$, every irreducible representation $\beta$ of $G_Q$ that is non-trivial on every factor $\SL_2(A/P)$, and every $d\ge1$,
\[\Bigl\|\sum_{w\in W_d}\beta(M_w)\Bigr\|_{\mathrm{op}}\ \le\ C\,|G_Q|^{1/10}\,(1+\eta)^{-d}\,F_d .\]
\end{theorem}
An irreducible representation of $G_Q$ is a tensor product $\bigotimes_{P\mid Q}\beta_P$; if it is non-trivial, Theorem~\ref{gap} applies to $G_{Q'}$, where $Q'$ is the product of the $P$ with $\beta_P$ non-trivial.

\begin{corollary}\label{exp} With the constant $\eta$ of Theorem~\ref{gap} and an absolute constant $C'$: for every square-free $Q$ prime to $T(T+1)$, every $a\in A$ prime to $Q$ and every $d\ge1$,
\[\Bigl|\sum_{w\in W_d}(-1)^{\operatorname{res}(aK(w)/Q)}\ -\ F_d\prod_{P\mid Q}\frac{-1}{|P|^2-1}\Bigr|\ \le\ C'\,|Q|^{13/10}\,(1+\eta)^{-d}\,F_d .\]
\end{corollary}

Theorem~\ref{gap} rests on the non-concentration theorem of \cite{E} and on the following flattening statement. Let $\mathcal G$ be the class of groups $G=G_1\times\dots\times G_n$ with $G_i=\SL_2(\F_{2^{L_i}})$, $L_i\ge2$, each value $L$ being taken by at most $2^L$ indices. The groups $G_Q$ belong to $\mathcal G$. We write $\pi_i$, $\pi_{\le i}$, $\pi_I$ for the projections to $G_i$, to $G_1\times\dots\times G_i$ and to $\prod_{i\in I}G_i$; $\prod_kS$ for the set of products of $k$ elements of $S$; $\chi_X$ for the uniform probability measure on $X$; $\tilde\mu(g)=\mu(g^{-1})$.

\begin{theorem}[flattening in products]\label{T} For all $0<\varepsilon<1$ and $C_1\ge1$ there are $\delta>0$ and $C$ such that, for every $G\in\mathcal G$ and all probability measures $\mu,\nu$ on $G$ with
\[\|\mu\|_2\ge|G|^{-1/2+\varepsilon}\quad\text{and}\quad\mu(gH)\le C_1[G:H]^{-\varepsilon}\]
for every $g\in G$ and every proper subgroup $H<G$,
one has $\|\mu*\nu\|_2\le C\,\|\mu\|_2^{1/2+\delta}\|\nu\|_2^{1/2}$.
\end{theorem}

\noindent\emph{Status.} Theorems~\ref{gap} and~\ref{T}, Corollary~\ref{exp} and all lemmas and propositions below: PROVED (proofs written in full below; nothing has been checked by a third party). Results quoted and not reproved: the non-concentration theorem and the flattening lemma for one factor of \cite[Theorem~1, Lemma~13]{E} (the latter rests on the product theorem \cite{PS,BGT} and on the lemma of Bourgain and Gamburd \cite{BG}); the lemma of Bourgain and Gamburd in the form \cite[Lemma~15]{Va}, which rests on the non-commutative Balog--Szemer\'edi--Gowers theorem \cite{Tao}; the theorem of Gowers in the form of Nikolov and Pyber \cite{Go,NP}; the inequality $|\prod_kS|/|S|\le(|\prod_3S|/|S|)^{k-2}$ for symmetric $S$ and $k\ge3$ \cite[Lemma~2.2]{He}; Dickson's classification of the subgroups of $\SL_2(\F_q)$ \cite[II.8.27]{Hup}; the fact that the letters generate $G_Q$ \cite[Theorem~3, \S3.6]{D1}. The constants are not explicit.

\noindent\emph{Related work.} Expansion for congruence quotients of subgroups of $\SL_2(\F_p[t])$ was obtained by Bradford \cite{Br} for $p\ge3$ and square-free moduli whose prime factors have distinct prime degrees, and by Longo and Salehi Golsefidy \cite{LSG} for $p>5$ and distinct degrees without small prime factors; Becker and Breuillard \cite{BB} discuss the case of all prime ideals in positive characteristic as open in general. The proof of Theorem~\ref{T} follows the plan of \cite[Section~3]{Va}. Three points differ: the number of isomorphic factors is not bounded (only the product of the factors of bounded size is); the statement on approximate homomorphisms used in \cite[Section~3.4]{Va}, which there comes from a theorem of Farah, is replaced by Proposition~\ref{appr}, proved below with constant $35$; and the classes of subgroups (Lemma~\ref{A5}) depend on the size of the fibres, so that their number is bounded independently of the degrees $L_i$. Theorem~\ref{gap} removes the condition and the hypothesis of the conditional statement of \cite[Section~7]{E}. The author has searched the literature in a targeted way only and cannot exclude prior work.

\noindent\emph{Production.} The mathematical content, the computations and the writing of this note were produced by Claude (Anthropic) under the author's direction. Nothing has been checked by a third party.

\section{Approximate homomorphisms}
\begin{lemma}[stability]\label{stab} Let $\Gamma$, $H$ be finite groups and $f:\Gamma\to H$ a map. Let $\eta$ be the proportion of pairs $(x,y)\in\Gamma^2$ with $f(xy)\ne f(x)f(y)$. If $\eta<1/6$, there is a homomorphism $\phi:\Gamma\to H$ such that the proportion of $x$ with $f(x)\ne\phi(x)$ is at most $\eta/(1-2\eta)$.
\end{lemma}
\begin{proof} For $x\in\Gamma$ and $v\in H$ let $p_x(v)$ be the proportion of $y$ with $f(xy)f(y)^{-1}=v$. Fix $x$ and draw $(y,z)$ uniformly in $\Gamma^2$. The pairs $(z,z^{-1}y)$ and $(xz,z^{-1}y)$ are each uniform in $\Gamma^2$; so, outside a set of proportion at most $2\eta$, both $f(y)=f(z)f(z^{-1}y)$ and $f(xy)=f(xz)f(z^{-1}y)$ hold, whence $f(xy)f(y)^{-1}=f(xz)f(z)^{-1}$. Thus $\max_vp_x(v)\ge\sum_vp_x(v)^2\ge1-2\eta>2/3$: there is a unique value $\phi(x)$ with $p_x(\phi(x))\ge1-2\eta$.

\emph{$\phi$ is a homomorphism.} Let $x,x'\in\Gamma$ and $y$ uniform. Each of $f(xx'y)f(y)^{-1}=\phi(xx')$, $f(x'y)f(y)^{-1}=\phi(x')$, $f(x\cdot x'y)f(x'y)^{-1}=\phi(x)$ fails for a proportion at most $2\eta$ of the $y$ (for the third, $x'y$ is uniform). As $6\eta<1$, some $y$ satisfies all three, and then $\phi(x)\phi(x')=f(xx'y)f(x'y)^{-1}\cdot f(x'y)f(y)^{-1}=\phi(xx')$.

\emph{Disagreement.} If $f(x)\ne\phi(x)$, then $p_x(f(x))\le1-p_x(\phi(x))\le2\eta$, so the proportion of $y$ with $f(xy)\ne f(x)f(y)$ is at least $1-2\eta$. The average over $x$ of this proportion is $\eta$; Markov's inequality concludes.
\end{proof}

Let $(G_i)_{i\in I}$ be a finite family of finite groups, $G_s=\prod_{i\in I}G_i$, and $(w_i)_{i\in I}$ non-negative weights. For $a,b\in G_s$ put $d(a,b)=\sum_{i:\,a_i\ne b_i}w_i$. This is a (pseudo-)distance, invariant under left and right translations, and $d(ab,a'b')\le d(a,a')+d(b,b')$.

\begin{proposition}[approximate homomorphisms]\label{appr} Let $\Gamma$ be a finite group, $\tau\ge0$ and $\psi:\Gamma\to G_s$ a map with $d(\psi(g)\psi(h),\psi(gh))\le\tau$ for all $g,h\in\Gamma$. There is a homomorphism $\phi:\Gamma\to G_s$ with $d(\psi(g),\phi(g))\le35\,\tau$ for every $g\in\Gamma$.
\end{proposition}
\begin{proof} Let $\eta_i$ be the proportion of pairs $(g,h)$ with $\psi_i(g)\psi_i(h)\ne\psi_i(gh)$, where $\psi_i$ is the coordinate of index $i$. The average over $(g,h)$ of $d(\psi(g)\psi(h),\psi(gh))$ is $\sum_iw_i\eta_i$, so $\sum_iw_i\eta_i\le\tau$. Let $I_0=\{i:\eta_i\ge1/7\}$; then $\sum_{i\in I_0}w_i\le7\tau$. For $i\notin I_0$, Lemma~\ref{stab} gives a homomorphism $\phi_i:\Gamma\to G_i$ disagreeing with $\psi_i$ on a proportion at most $\eta_i/(1-2/7)=\tfrac75\eta_i$ of the $g$; for $i\in I_0$ put $\phi_i=1$. Let $\phi=(\phi_i)_i$. The average over $g$ of $d(\psi(g),\phi(g))$ is at most $7\tau+\tfrac75\tau=8.4\,\tau$.

Let $E=\{g:d(\psi(g),\phi(g))\le17\tau\}$. Then $|E|>|\Gamma|/2$: by Markov's inequality if $\tau>0$ (as $8.4<17/2$), and because $E=\Gamma$ if $\tau=0$. For any $g\in\Gamma$, $E$ and $gE^{-1}$ both have more than $|\Gamma|/2$ elements, hence meet: $g=g_1g_2$ with $g_1,g_2\in E$. Then
\[d(\psi(g),\phi(g))\le d(\psi(g),\psi(g_1)\psi(g_2))+d(\psi(g_1)\psi(g_2),\phi(g_1)\phi(g_2))\le\tau+17\tau+17\tau.\qedhere\]
\end{proof}

We use Proposition~\ref{appr} in the following form. Let $G=G_l\times G_s$ with $G_s=\prod_{i\in I}G_i$, $n=|I|$, $\pi_l,\pi_s$ the two projections, and $d$ the distance above with weights $w_i=\log|G_i|$.

\begin{lemma}[element at large distance]\label{L21} Let $0<\delta,\delta'$ and $0<\varepsilon<1$ with $\delta<\varepsilon$ and $38\,\delta'+\delta<\varepsilon(\varepsilon-\delta)$. Let $S\subset G$ be a symmetric set with $\pi_l(\prod_3S)=G_l$, $|\prod_3S|\le|G|^{1-\varepsilon+\delta}$, $2^n\le|G|^{\delta'}$, and $|S\cap gH|\le[G:H]^{-\varepsilon}|G|^{\delta}|S|$ for every $g$ and every proper subgroup $H<G$. Then there is $g\in\prod_9S$ with $\pi_l(g)=1$ and $d(\pi_s(g),1)>\delta'\log|G|$.
\end{lemma}
\begin{proof} Put $\tau=\delta'\log|G|$ and suppose that every $g\in\prod_9S$ with $\pi_l(g)=1$ satisfies $d(\pi_s(g),1)\le\tau$. For each $x\in G_l$ choose $h_x\in\prod_3S$ with $\pi_l(h_x)=x$ and put $\psi(x)=\pi_s(h_x)$. As $S$ is symmetric, $h_xh_yh_{xy}^{-1}\in\prod_9S$ has trivial projection to $G_l$, so $d(\psi(x)\psi(y),\psi(xy))\le\tau$. Likewise, for $h\in\prod_3S$, $x=\pi_l(h)$ and any $y\in G_l$, $h\,h_y\,h_{xy}^{-1}\in\prod_9S$ has trivial projection to $G_l$, so $d(\pi_s(h)\psi(y),\psi(xy))\le\tau$; together with $d(\psi(x)\psi(y),\psi(xy))\le\tau$ and right invariance, $d(\pi_s(h),\psi(x))\le2\tau$. Proposition~\ref{appr} gives a homomorphism $\phi:G_l\to G_s$ with $d(\psi,\phi)\le35\tau$ everywhere.

Let $H=\{(x,\phi(x)):x\in G_l\}$, a subgroup of $G$ of index $|G_s|$. For $h\in\prod_3S$ the coset $hH$ contains a unique element $g_1$ with $\pi_l(g_1)=1$, namely $\pi_s(g_1)=\pi_s(h)\phi(\pi_l(h))^{-1}$, and $d(\pi_s(g_1),1)\le d(\pi_s(h),\psi(x))+d(\psi(x),\phi(x))\le37\tau$ with $x=\pi_l(h)$. The set $J$ of indices where $g_1$ is non-trivial therefore satisfies $\prod_{i\in J}|G_i|\le|G|^{37\delta'}$; there are at most $2^n$ sets $J$ and, for each, at most $|G|^{37\delta'}$ elements $g_1$. Thus $\prod_3S$, hence $S$ (as $s=ss^{-1}s$), lies in at most $|G|^{38\delta'}$ cosets of $H$, and one of them contains at least $|G|^{-38\delta'}|S|$ elements of $S$. Now $|G_l|\le|\prod_3S|\le|G|^{1-\varepsilon+\delta}$ forces $|G_s|\ge|G|^{\varepsilon-\delta}>1$; so $H$ is proper, and the hypothesis on $S$ gives $|G|^{-38\delta'}\le|G_s|^{-\varepsilon}|G|^{\delta}\le|G|^{-\varepsilon(\varepsilon-\delta)+\delta}$, contradicting $38\delta'+\delta<\varepsilon(\varepsilon-\delta)$.
\end{proof}

\section{Subgroups of $\SL_2(\F_q)$, $q$ even}
Let $q=2^L\ge4$ and $\Gamma=\SL_2(\F_q)$, a simple group with trivial centre. We use three facts. (F1) Every non-trivial complex representation of $\Gamma$ has degree $\ge q-1>|\Gamma|^{1/4}$. (F2) Every proper subgroup has index $\ge q+1>|\Gamma|^{1/3}$, and the centraliser of a non-trivial element (contained in a maximal torus or a Sylow $2$-subgroup) has index $\ge q(q-1)>|\Gamma|^{1/3}$. (F3) Dickson's classification \cite[II.8.27]{Hup}: a subgroup of $\Gamma$ is an elementary abelian $2$-group, a cyclic group of odd order, a dihedral group of order $2r$ with $r$ odd, a subgroup of a Borel subgroup, or a conjugate of $\SL_2(\F_{2^k})$ with $k\mid L$.

\begin{lemma}[classes of subgroups adapted to a size $D$]\label{A5} Let $L\ge2$, $0<\kappa\le1/6$, $0<\varepsilon_1<1$, $t=\lfloor\log_2(2/\varepsilon_1)\rfloor$, and let $D$ be a real number with $D\ge|\Gamma|^{\varepsilon_1}$ and $D^{1-\kappa}>1$. Let $\mathcal H_0$ be the set of subgroups of order $<D^{1-\kappa}$; $\mathcal H_1$ the maximal tori (cyclic of order $q\pm1$) and the Sylow $2$-subgroups; $\mathcal H_2$ the Borel subgroups; and, for $1\le j\le t$, $\mathcal H_{2+j}$ the conjugates of the $\SL_2(\F_{2^k})$ with $k\mid L$, $1<k<L$, of order $\ge D^{1-\kappa}$ and with $\Omega(L/k)=t+1-j$ ($\Omega$: number of prime factors with multiplicity). Then:
\begin{itemize}
\item[(i)] each class is stable under conjugation, and the members of the classes $\mathcal H_j$, $j\ge1$, are proper non-trivial subgroups, hence have proper normalisers;
\item[(ii)] every proper subgroup of $\Gamma$ has a subgroup of index $\le2$ contained in a member of one of the classes $\mathcal H_0,\dots,\mathcal H_{2+t}$;
\item[(iii)] for $j\ge1$, the intersection of two distinct members of $\mathcal H_j$ has a subgroup of index $\le2$ contained in a member of a class $\mathcal H_{j'}$ with $j'<j$.
\end{itemize}
The number of classes, $3+t$, depends only on $\varepsilon_1$.
\end{lemma}
\begin{proof} \emph{Subfield subgroups of order $\ge D^{1-\kappa}$ have $\Omega(L/k)\le t$.} Indeed $8^k>|\SL_2(\F_{2^k})|\ge D^{1-\kappa}\ge|\Gamma|^{\varepsilon_1(1-\kappa)}\ge(8^L/2)^{5\varepsilon_1/6}$, so $k>\frac5{18}\varepsilon_1(3L-1)\ge\frac{25}{36}\varepsilon_1L>\varepsilon_1L/2$ (as $3L-1\ge\frac52L$), whence $L/k<2/\varepsilon_1$ and $\Omega(L/k)\le\log_2(L/k)<\log_2(2/\varepsilon_1)$, i.e.\ $\Omega(L/k)\le t$. As $k<L$, also $\Omega(L/k)\ge1$, so $j=t+1-\Omega(L/k)\in\{1,\dots,t\}$.

(i) is clear. (ii) By (F3): an elementary abelian $2$-group consists of commuting unipotent elements, which have the same fixed point on the projective line, so it lies in a Sylow $2$-subgroup; a cyclic group of odd order lies in a maximal torus; a dihedral group has a cyclic subgroup of index $2$; $\SL_2(\F_2)$ is dihedral. A proper conjugate of $\SL_2(\F_{2^k})$, $k>1$, lies in $\mathcal H_0$ if its order is $<D^{1-\kappa}$, and otherwise in a class $\mathcal H_{2+j}$ by the first paragraph.

(iii) Two distinct maximal tori, two distinct Sylow $2$-subgroups, or a torus and a Sylow $2$-subgroup meet trivially, and $\{1\}\in\mathcal H_0$; two distinct Borel subgroups meet in a split torus, a member of $\mathcal H_1$. Let $H_1\ne H_2$ in $\mathcal H_{2+j}$, with fields $\F_{2^{k_1}},\F_{2^{k_2}}$ and $\Omega(L/k_1)=\Omega(L/k_2)$. If $H_1\cap H_2=H_1$, then $H_1\subsetneq H_2$; by (F3) in $H_2$, $k_1\mid k_2$ and $k_1<k_2$, so $\Omega(L/k_1)>\Omega(L/k_2)$, which is excluded; likewise for $H_2$. So $H_1\cap H_2$ is a proper subgroup of $H_1\simeq\SL_2(\F_{2^{k_1}})$, and by (F3) in $H_1$ it has a subgroup of index $\le2$ contained in a Sylow $2$-subgroup, a torus or a Borel subgroup of $H_1$ (contained respectively in a Sylow $2$-subgroup, a maximal torus or a Borel subgroup of $\Gamma$, members of $\mathcal H_1$ or $\mathcal H_2$), or is conjugate in $\Gamma$ to $\SL_2(\F_{2^{k'}})$ with $k'\mid k_1$, $1<k'<k_1$. In the last case either its order is $<D^{1-\kappa}$ and it lies in $\mathcal H_0$, or it lies in $\mathcal H_{2+j'}$ with $j'=t+1-\Omega(L/k')<j$, since $\Omega(L/k')>\Omega(L/k_1)$.
\end{proof}

\begin{lemma}[flattening for one factor {\cite[Lemma~13]{E}}]\label{A4} For every $\varepsilon>0$ there are $\delta>0$ and $C_\varepsilon\ge1$ such that for every even $q\ge4$ and all probability measures $\mu,\nu$ on $\Gamma=\SL_2(\F_q)$ with $\|\mu\|_2>|\Gamma|^{-1/2+\varepsilon}$ and $\mu(gH)<|\Gamma|^{-\varepsilon}$ for every $g$ and every proper subgroup $H$, one has $\|\mu*\nu\|_2\le C_\varepsilon\|\mu\|_2^{1/2+\delta}\|\nu\|_2^{1/2}$.
\end{lemma}

\section{Proof of Theorem~\ref{T}}
\subsection{Reductions}
\begin{proposition}[growth]\label{C} For every $0<\varepsilon<1$ there are $\delta>0$ and $X_0$ such that, for every $G\in\mathcal G$ with $|G|\ge X_0$ and every non-empty symmetric $S\subset G$ with
\[|S|\le|G|^{1-\varepsilon}\quad\text{and}\quad|S\cap gH|\le[G:H]^{-\varepsilon}|G|^{\delta}|S|\ \text{ for every $g$ and every proper $H<G$,}\]
one has $|\prod_3S|\ge|G|^{\delta}|S|$.
\end{proposition}
\begin{proposition}[growth, large factors]\label{Cp} For every $0<\varepsilon<1$ there are $\delta>0$ and $M$ such that the conclusion of Proposition~\ref{C} holds for every $G=G_1\times\dots\times G_n$ with $G_i=\SL_2(\F_{2^{L_i}})$ and $|G_i|\ge M$ for all $i$ (with no condition on the number of repetitions, nor on $|G|$). Moreover $\delta\le\varepsilon^2/80$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{T} from Proposition~\ref{C}] Let $\delta_C,X_0$ be given by Proposition~\ref{C} (by the proof below, $\delta_C<\varepsilon$), $R$ the absolute constant of the lemma of Bourgain and Gamburd \cite[Lemma~15]{Va}, and $\delta=\delta_C/(2R)$. By Young's inequality $\|\mu*\nu\|_2\le\min(\|\mu\|_2,\|\nu\|_2)\le\|\mu\|_2^{1/2}\|\nu\|_2^{1/2}$, and $\|\mu\|_2^{-\delta}\le|G|^{\delta/2}$; so the statement holds with $C=X_1^{\delta/2}$ for the $G$ of order $<X_1$, whatever $X_1$. Let $|G|\ge X_1\ge X_0$ and suppose $\|\mu*\nu\|_2>\|\mu\|_2^{1/2+\delta}\|\nu\|_2^{1/2}$. Put $K=\|\mu\|_2^{-\delta}$; then $K\le|G|^{\delta/2}$ and, since $\|\mu\|_2^2\le\max_g\mu(g)\le C_1|G|^{-\varepsilon}$, $K>2$ for $X_1$ large. The lemma of Bourgain and Gamburd gives a symmetric set $S$ and an absolute $c>0$ with $|S|\le c^{-1}K^R\|\mu\|_2^{-2}$, $|\prod_3S|\le c^{-1}K^R|S|$ and $\tilde\mu*\mu(g)\ge cK^{-R}|S|^{-1}$ for $g\in S$. Then $|S|\le c^{-1}|G|^{R\delta/2+1-2\varepsilon}\le|G|^{1-\varepsilon}$ for $X_1$ large, and for every coset $gH$ of a proper subgroup,
\[|S\cap gH|\,cK^{-R}|S|^{-1}\le\tilde\mu*\mu(gH)=\sum_a\mu(a)\mu(agH)\le\max_h\mu(hH)\le C_1[G:H]^{-\varepsilon},\]
so $|S\cap gH|\le c^{-1}C_1|G|^{R\delta/2}[G:H]^{-\varepsilon}|S|\le[G:H]^{-\varepsilon}|G|^{\delta_C}|S|$ for $X_1$ large (as $R\delta/2=\delta_C/4$). Proposition~\ref{C} gives $|\prod_3S|\ge|G|^{\delta_C}|S|$, contradicting $|\prod_3S|\le c^{-1}|G|^{\delta_C/4}|S|$ for $X_1$ large.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{C} from Proposition~\ref{Cp}] Let $\delta',M$ be given by Proposition~\ref{Cp} for $\varepsilon/2$, and $\delta=\delta'/3$. Write $G=N\times G'$ where $N$ is the product of the factors of order $<M$; by the definition of $\mathcal G$, $|N|\le N_0$ with $N_0$ depending only on $M$. Let $S'$ be the image of $S$ in $G'$; it is symmetric and $|S'|\le|S|\le N_0|S'|$. For $|G|\ge X_0$ large: $|S'|\le|G|^{1-\varepsilon}\le|G'|^{1-\varepsilon/2}$; and for a proper $H'<G'$, $N\times H'$ is a proper subgroup of $G$ of index $[G':H']$, so $|S'\cap g'H'|\le|S\cap(N\times g'H')|\le[G':H']^{-\varepsilon}|G|^{\delta}N_0|S'|\le[G':H']^{-\varepsilon/2}|G'|^{\delta'}|S'|$. Hence $|\prod_3S|\ge|\prod_3S'|\ge|G'|^{\delta'}|S'|\ge|G'|^{\delta'}N_0^{-1}|S|\ge|G|^{\delta}|S|$.
\end{proof}

\subsection{Constants}
From now on $\varepsilon$ is fixed and $G$ is as in Proposition~\ref{Cp}. Put
\[\kappa=\frac\varepsilon6,\quad\delta_2=\frac{\varepsilon^2}{80},\quad\varepsilon_1=\frac{\varepsilon\delta_2}{6},\quad m=2+\lfloor\log_2(2/\varepsilon_1)\rfloor,\quad k_0=2^m+1,\quad\varepsilon_2=\min\Bigl(\frac{\varepsilon_1\kappa}{2\cdot10^m},\frac1{96}\Bigr).\]
Let $\delta_4>0$ and $C_4\ge1$ be the exponent and the constant of Lemma~\ref{A4} for $\varepsilon_2$, and
\[\delta_1=\min\Bigl(\frac{\delta_4}2,\frac1{96}\Bigr),\qquad\delta=\frac{\delta_1\,\varepsilon\,\delta_2}{6\,(10/\varepsilon+2k_0+6)}.\]
Then $\delta\le\varepsilon^2/80$. Finally $M$ is chosen so large that for every $x\ge M$: (M1) $2+2\log_2x\le x^{\delta}$; (M2) $x^{\delta_2}\ge2$; (M3) $x^{\varepsilon_1\kappa/10^m}\ge2^{60}$; (M4) $(2^m-1)x^{-\kappa/2}\le\frac12$; (M5) $2x^{-\varepsilon_2}<1$; (M6) $C_4\le x^{\delta}$. All these quantities depend only on $\varepsilon$. For $D\ge|G_i|^{\varepsilon_1}$, Lemma~\ref{A5} for $G_i$ with the constants $\kappa,\varepsilon_1$ above (for which $2+t=m$) gives classes $\mathcal H_0,\dots,\mathcal H_m$ of subgroups of $G_i$, depending on $D$.

\subsection{Regular tree}
\begin{lemma}[regular tree]\label{arbre} Let $S\subset G$ be non-empty. There are a non-empty $A\subset S$ and integers $D_1,\dots,D_n\ge1$ such that, for every $i$ and every $v\in\pi_{\le i-1}(A)$, the fibre $F_i(v)=\{h\in G_i:(v,h)\in\pi_{\le i}(A)\}$ has exactly $D_i$ elements, and $|A|=\prod_iD_i\ge|S|\prod_i(2+2\log_2|G_i|)^{-1}$.
\end{lemma}
\begin{proof} We construct $S=A_n\supset A_{n-1}\supset\dots\supset A_0=A$, the fibre property holding for $A_{i-1}$ at all levels $\ge i$. From $A_i$ to $A_{i-1}$: for $v\in\pi_{\le i-1}(A_i)$ let $c(v)$ be the number of $h$ with $(v,h)\in\pi_{\le i}(A_i)$; the number of elements of $A_i$ above $v$ is $c(v)\prod_{j>i}D_j$. Sort the $v$ by $a=\lfloor\log_2c(v)\rfloor\in\{0,\dots,\lfloor\log_2|G_i|\rfloor\}$, keep the value of $a$ carrying the most elements of $A_i$, and for each kept $v$ keep exactly $D_i=2^a$ of its $c(v)<2^{a+1}$ successors, with everything above them. We lose at most a factor $2(1+\log_2|G_i|)$, and the fibres at levels $>i$ above the kept vertices are unchanged.
\end{proof}
Consequences. (R1) If $a$ is uniform in $A$ then, conditionally on $\pi_{\le i-1}(a)=v$, $\pi_i(a)$ is uniform on $F_i(v)$. (R2) For every set of indices $I$ there is $A_I\subset A$ with $|A_I|=\prod_{i\in I}D_i$ on which $\pi_I$ is injective: choose, for each $i\notin I$ and each vertex $v$, a single element of $F_i(v)$; two distinct elements of the resulting set first differ at a level $i\in I$.

Apply Lemma~\ref{arbre} to the set $S$ of Proposition~\ref{Cp}; by (M1), $|A|\ge|G|^{-\delta}|S|$. Put $c_0=1/12$ and
\[I_l=\{i:D_i\ge|G_i|^{1-c_0}\},\quad I_m=\{i:|G_i|^{\varepsilon_1}\le D_i<|G_i|^{1-c_0}\},\quad I_t=\{i:D_i<|G_i|^{\varepsilon_1}\},\]
$G_l=\prod_{i\in I_l}G_i$, $G_s=\prod_{i\notin I_l}G_i$, with projections $\pi_l$, $\pi_s$.

\subsection{Medium indices}
\begin{lemma}[non-concentrated coordinates]\label{bon} There are a non-empty $B_0\subset S$ and a partition $\{1,\dots,n\}=J_g\sqcup J_b$ such that $\prod_{i\in J_b}|G_i|\le|G|^{6\delta/\varepsilon}$ and, for every $i\in J_g$, every $g\in G_i$ and every proper subgroup $H<G_i$, $|\{x\in B_0:\pi_i(x)\in gH\}|\le|G_i|^{-\kappa}|B_0|$.
\end{lemma}
\begin{proof} Start with $B_0=S$, $J_b=\emptyset$. As long as there are $i\notin J_b$ and a coset $gH\subset G_i$ of a proper subgroup violating the inequality, replace $B_0$ by $\{x\in B_0:\pi_i(x)\in gH\}$ and put $i$ into $J_b$. At the end, $|B_0|\ge|S|\prod_{i\in J_b}|G_i|^{-\kappa}$, and $B_0$ lies in a coset of the subgroup $\{x:\pi_i(x)\in H_i\ (i\in J_b)\}$, proper if $J_b\ne\emptyset$ and of index $\ge\prod_{i\in J_b}|G_i|^{1/3}$ by (F2). The hypothesis on $S$ gives $\prod_{J_b}|G_i|^{-\kappa}\le\prod_{J_b}|G_i|^{-\varepsilon/3}|G|^{\delta}$, i.e.\ $\prod_{J_b}|G_i|^{\varepsilon/6}\le|G|^{\delta}$.
\end{proof}

\begin{lemma}[non-concentration of twisted products]\label{tordu} Let $\Gamma=G_i$, $\rho$ a probability measure on $\Gamma$ with $\rho(gH)\le|\Gamma|^{-\kappa}$ for every coset of every proper subgroup, and $D\ge|\Gamma|^{\varepsilon_1}$. Let $0\le k\le m$ and $A_1,\dots,A_{2^k}\subset\Gamma$ sets with $D$ elements. If $y_1,\dots,y_{2^k-1}$ are independent with law $\rho$, and $\mathcal H_0,\dots,\mathcal H_m$ are the classes of Lemma~\ref{A5} for $\Gamma$ and $D$, then with probability at least $1-(2^k-1)|\Gamma|^{-\kappa/2}$ the measure
\[\lambda=\chi_{A_1}*1_{y_1}*\chi_{A_2}*1_{y_2}*\dots*1_{y_{2^k-1}}*\chi_{A_{2^k}}\]
satisfies $\lambda(gH)<D^{-\kappa/10^k}$ for every $g\in\Gamma$ and every $H\in\mathcal H_0\cup\dots\cup\mathcal H_k$.
\end{lemma}
\begin{proof} Induction on $k$. For $k=0$ and $H\in\mathcal H_0$: $\lambda(gH)=|A_1\cap gH|/D\le|H|/D<D^{-\kappa}$. Let $k\ge1$ and write $\lambda=\lambda'*1_y*\lambda''$, where $y=y_{2^{k-1}}$ and $\lambda',\lambda''$ are the measures of the same form, at rank $k-1$, built on the two halves; $\lambda'$, $\lambda''$ and $y$ are independent. Put $u=D^{\kappa/10^{k-1}}$; by (M3), $u\ge2^{60}$. With probability $\ge1-(2^k-2)|\Gamma|^{-\kappa/2}$, both $\lambda'$ and $\lambda''$ satisfy the conclusion at rank $k-1$, that is $\lambda'(gH),\lambda''(gH)<1/u$ for $H\in\mathcal H_0\cup\dots\cup\mathcal H_{k-1}$. Fix such $\lambda',\lambda''$; it suffices to show that the conclusion at rank $k$ holds for every $y$ outside a set of $\rho$-measure $\le|\Gamma|^{-\kappa/2}$.

\emph{Classes of index $<k$.} If $H\in\mathcal H_j$, $j<k$: $\lambda(gH)=\sum_b(1_y*\lambda'')(b)\,\lambda'(gHb^{-1})$ and $gHb^{-1}$ is a left coset of the conjugate $bHb^{-1}\in\mathcal H_j$; so $\lambda(gH)<1/u\le D^{-\kappa/10^k}$, for every $y$.

\emph{Class of index $k$.} Let $H\in\mathcal H_k$ and $g$ with $\lambda(gH)\ge D^{-\kappa/10^k}=u^{-1/10}$. Let $(h_j)$ be a system of representatives of the left cosets of $H$. Sorting $b$ according to the coset $yb\in h_jH$ gives $\lambda(gH)=\sum_j\lambda'(B_j)\lambda''(C_j)$ with $B_j=gHh_j^{-1}$ and $C_j=y^{-1}h_jH$; the $B_j$ are pairwise disjoint, and so are the $C_j$. If for every $j$ one of $\lambda'(B_j)$, $\lambda''(C_j)$ were $<u^{-1/10}/2$, the sum would be $<u^{-1/10}$. So there is $j$ with $\lambda'(B_j)\ge u^{-1/10}/2$ and $\lambda''(C_j)\ge u^{-1/10}/2$. Put $H_1=h_jHh_j^{-1}$ and $H_2=y^{-1}H_1y$, both in $\mathcal H_k$. Since $B_j^{-1}B_j=H_1$ and $C_jC_j^{-1}=H_2$,
\[\tilde\lambda'*\lambda'(H_1)\ge\lambda'(B_j)^2\ge\tfrac14u^{-1/5},\qquad\lambda''*\tilde\lambda''(H_2)\ge\lambda''(C_j)^2\ge\tfrac14u^{-1/5}.\]
Let $\mathcal M_1$ (resp.\ $\mathcal M_2$) be the set of $H_1\in\mathcal H_k$ (resp.\ $H_2$) satisfying the first (resp.\ second) inequality; these sets depend only on $\lambda'$ and $\lambda''$. So $y$ lies in the union, over $(H_1,H_2)\in\mathcal M_1\times\mathcal M_2$, of the sets $\{y:yH_2y^{-1}=H_1\}$, each of which is empty or a coset of the normaliser of $H_2$, proper by Lemma~\ref{A5}(i), hence of $\rho$-measure $\le|\Gamma|^{-\kappa}$.

\emph{Size of $\mathcal M_1$ and $\mathcal M_2$.} Let $H_1\ne H_1'$ in $\mathcal M_1$. By Lemma~\ref{A5}(iii), $H_1\cap H_1'$ has a subgroup $K$ of index $\le2$ contained in some $H^\sharp\in\mathcal H_{j'}$, $j'<k$. For any set $X$, $\tilde\lambda'*\lambda'(X)=\sum_a\lambda'(a)\lambda'(aX)$; hence $\tilde\lambda'*\lambda'(H_1\cap H_1')\le2\max_x\lambda'(xH^\sharp)<2/u$. If $\mathcal M_1$ had at least $u^{1/4}$ elements, take $M_0=\lceil u^{1/4}\rceil\le2u^{1/4}$ of them; Bonferroni's inequality would give
\[1\ \ge\ M_0\cdot\tfrac14u^{-1/5}-\tfrac{M_0^2}2\cdot\tfrac2u\ \ge\ \tfrac14u^{1/20}-4u^{-1/2}\ >1,\]
since $u^{1/20}\ge8$. So $|\mathcal M_1|<u^{1/4}$. The same holds for $\mathcal M_2$, using $\lambda''*\tilde\lambda''(X)=\sum_b\lambda''(b)\lambda''(Xb)$ and the fact that $xKb$ is a left coset of a conjugate of $K$, contained in a conjugate of $H^\sharp$, which lies in $\mathcal H_{j'}$.

There are therefore fewer than $u^{1/2}\le D^{\kappa/2}\le|\Gamma|^{\kappa/2}$ pairs, and the set of excluded $y$ has $\rho$-measure $\le|\Gamma|^{-\kappa/2}$.
\end{proof}

\begin{lemma}[$\ell^2$ gain]\label{gain} Let $\Gamma=G_i$, $\rho$ as in Lemma~\ref{tordu}, $|\Gamma|^{\varepsilon_1}\le D<|\Gamma|^{1-c_0}$, and $A_1,\dots,A_{2^m+1}\subset\Gamma$ sets with $D$ elements. If $y_1,\dots,y_{2^m-1}$ are independent with law $\rho$, then with probability at least $\frac12$ the measure $\lambda=\chi_{A_1}*1_{y_1}*\dots*1_{y_{2^m-1}}*\chi_{A_{2^m}}$ satisfies
\[\|\lambda*\chi_{A_{2^m+1}}\|_2\le C_4\,D^{-1/2-\delta_1}.\]
\end{lemma}
\begin{proof} By Lemma~\ref{tordu} with $k=m$ and (M4), with probability $\ge\frac12$ one has $\lambda(gH^\sharp)<D^{-\kappa/10^m}$ for every member $H^\sharp$ of a class. Every proper subgroup $H$ has a subgroup of index $\le2$ contained in such an $H^\sharp$ (Lemma~\ref{A5}(ii)), so, by (M5), $\lambda(gH)<2D^{-\kappa/10^m}\le2|\Gamma|^{-2\varepsilon_2}<|\Gamma|^{-\varepsilon_2}$. Also $\|\lambda\|_2\le\|\chi_{A_1}\|_2=D^{-1/2}$. If $\|\lambda\|_2>|\Gamma|^{-1/2+\varepsilon_2}$, Lemma~\ref{A4} gives $\|\lambda*\chi_{A_{2^m+1}}\|_2\le C_4\|\lambda\|_2^{1/2+\delta_4}D^{-1/4}\le C_4D^{-1/2-\delta_4/2}$. Otherwise, by Young's inequality, $\|\lambda*\chi_{A_{2^m+1}}\|_2\le\|\lambda\|_2\le|\Gamma|^{-1/2+\varepsilon_2}$, and since $D<|\Gamma|^{1-c_0}$, $D^{-1/2-\delta_1}\ge|\Gamma|^{-(1-c_0)(1/2+\delta_1)}\ge|\Gamma|^{-1/2+3c_0/8}\ge|\Gamma|^{-1/2+\varepsilon_2}$, because $\delta_1\le c_0/8$ and $\varepsilon_2\le c_0/8$.
\end{proof}

\begin{lemma}[growth from the medium indices]\label{moyen} Put $P_m=\prod_{i\in I_m\cap J_g}D_i$. Then $|\prod_{2^{m+1}}S|\ge|G|^{-\delta}\,|A|\,P_m^{\delta_1}$.
\end{lemma}
\begin{proof} Let $H(\cdot)$ denote Shannon entropy; for a law $p$ on a finite set, $\log|\mathrm{supp}\,p|\ge H(p)\ge-\log\|p\|_2^2$; conditioning decreases entropy. Let $a_1,\dots,a_{k_0}$ be independent and uniform in $A$ ($k_0=2^m+1$) and, for $x=(x_1,\dots,x_{k_0-2})\in B_0^{k_0-2}$,
\[X=a_1x_1a_2x_2\cdots x_{k_0-2}\,a_{k_0-1}\,a_{k_0}\ \in\ \textstyle\prod_{2^{m+1}}S .\]
For fixed $x$, $H(X)=\sum_{i=1}^nH(\pi_i(X)\mid\pi_{\le i-1}(X))\ge\sum_iH(\pi_i(X)\mid\mathfrak g_i)$, where $\mathfrak g_i=(\pi_{\le i-1}(a_j))_{j\le k_0}$, since $\pi_{\le i-1}(X)$ is a function of $\mathfrak g_i$. Conditionally on $\mathfrak g_i=(v_j)_j$, by (R1) the $\pi_i(a_j)$ are independent and uniform on the fibres $F_i(v_j)$, all with $D_i$ elements; the law of $\pi_i(X)$ is then $\lambda*\chi_{F_i(v_{k_0})}$, where $\lambda$ is the measure of Lemma~\ref{gain} for the sets $F_i(v_1),\dots,F_i(v_{2^m})$ and the points $y_j=\pi_i(x_j)$. In all cases $H(\lambda*\chi_{F_i(v_{k_0})})\ge\log D_i$.

Now draw $x_1,\dots,x_{k_0-2}$ independently and uniformly in $B_0$. For fixed $i$ the $y_j=\pi_i(x_j)$ are independent with law $\rho_i=\pi_i(\chi_{B_0})$, and for $i\in J_g$ this law satisfies the hypothesis of Lemma~\ref{tordu} (Lemma~\ref{bon}). For $i\in I_m\cap J_g$ and all $(v_j)$, Lemma~\ref{gain} gives, with probability $\ge\frac12$, $H(\lambda*\chi)\ge(1+2\delta_1)\log D_i-2\log C_4$; so the expectation over $x$ of $H(\lambda*\chi)$ is $\ge(1+\delta_1)\log D_i-\log C_4$. Summing,
\[\mathbb E_x\,H(X)\ \ge\ \sum_i\log D_i+\delta_1\sum_{i\in I_m\cap J_g}\log D_i-n\log C_4=\log|A|+\delta_1\log P_m-n\log C_4.\]
So there is $x$ for which the support of $X$ has at least $C_4^{-n}|A|P_m^{\delta_1}$ elements, and $C_4^n\le|G|^{\delta}$ by (M6).
\end{proof}

\subsection{Large indices}
\begin{lemma}[surjectivity]\label{surj} $\pi_l(\prod_3A)=G_l$.
\end{lemma}
\begin{proof} Let $i_1<\dots<i_r$ be the elements of $I_l$; we show by induction on $t$ that $\pi_{\{i_1,\dots,i_t\}}(\prod_3A)$ is the whole product. Assume it at rank $t-1$ (nothing to assume if $t=1$) and let $g$ be in the product of the first $t$ factors. There are $h_1,h_2,h_3\in A$ whose product has the right coordinates of indices $i_1,\dots,i_{t-1}$. Let $E_e=\{x\in A:\pi_{\le i_t-1}(x)=\pi_{\le i_t-1}(h_e)\}$; then $\pi_{i_t}(E_e)$ has $D_{i_t}\ge|G_{i_t}|^{1-1/12}$ elements, and the elements of $E_e$ have the same coordinates as $h_e$ at the indices $i_1,\dots,i_{t-1}$. By (F1), $|\pi_{i_t}(E_1)||\pi_{i_t}(E_2)||\pi_{i_t}(E_3)|\ge|G_{i_t}|^{3-1/4}>|G_{i_t}|^3/(q-1)$, and the theorem of Gowers in the form of Nikolov and Pyber \cite{Go,NP} (if $m$ is the smallest degree of a non-trivial complex representation of a finite group $\Gamma$ and $|X||Y||Z|>|\Gamma|^3/m$, then $XYZ=\Gamma$) gives $\pi_{i_t}(E_1)\pi_{i_t}(E_2)\pi_{i_t}(E_3)=G_{i_t}$: we may choose $x_e\in E_e$ with $\pi_{i_t}(x_1x_2x_3)=\pi_{i_t}(g)$.
\end{proof}

\begin{lemma}[growth from the large indices]\label{grand} Put $P_l=\prod_{i\in I_l}D_i$. If $|\prod_3S|\le|G|^{1-\varepsilon+\delta}$, then $|\prod_{12}S|\ge|G|^{\varepsilon\delta_2/3-\delta}\,P_l$.
\end{lemma}
\begin{proof} Apply Lemma~\ref{L21} to the decomposition $G=G_l\times G_s$ with $\delta'=\delta_2$: $\pi_l(\prod_3S)=G_l$ by Lemma~\ref{surj}; $2^n\le|G|^{\delta_2}$ by (M2); $38\delta_2+\delta\le39\varepsilon^2/80<\varepsilon(\varepsilon-\delta)$. So there is $g\in\prod_9S$ with $\pi_l(g)=1$ and $\sum_{i\notin I_l,\ \pi_i(g)\ne1}\log|G_i|>\delta_2\log|G|$. An element commutes with $g$ if and only if each of its coordinates commutes with that of $g$; by (F2) the centraliser $C(g)$ has index $>|G|^{\delta_2/3}$, and it is proper. Each coset $xC(g)$ contains at most $[G:C(g)]^{-\varepsilon}|G|^{\delta}|S|$ elements of $S$, so $S$ meets at least $[G:C(g)]^{\varepsilon}|G|^{-\delta}\ge|G|^{\varepsilon\delta_2/3-\delta}$ cosets, and the set $T=\{sgs^{-1}:s\in S\}\subset\prod_{11}S$ has at least as many elements, all with trivial projection to $G_l$. Let $A_{I_l}\subset A$ be given by (R2), with $P_l$ elements, on which $\pi_l$ is injective. The map $(h,a)\mapsto ha$ from $T\times A_{I_l}$ to $\prod_{12}S$ is injective, since $\pi_l(ha)=\pi_l(a)$ determines $a$, and then $h$.
\end{proof}

\subsection{End of the proof of Proposition~\ref{Cp}}
If $|\prod_3S|>|G|^{1-\varepsilon+\delta}$, then $|\prod_3S|>|G|^{\delta}|S|$ and we are done. Otherwise Lemmas~\ref{moyen} and~\ref{grand} apply. Let $P_r=\prod_{i\in I_t\cup(I_m\cap J_b)}D_i$, so that $|A|=P_mP_lP_r$; then $P_r\le\prod_i|G_i|^{\varepsilon_1}\cdot\prod_{i\in J_b}|G_i|\le|G|^{\varepsilon_1+6\delta/\varepsilon}$. Multiplying the inequality of Lemma~\ref{moyen} by the $\delta_1$-th power of that of Lemma~\ref{grand}, and using $|A|\ge|G|^{-\delta}|S|$ and $\delta_1\le1$:
\begin{align*}\Bigl|\prod_{2^{m+1}}S\Bigr|\cdot\Bigl|\prod_{12}S\Bigr|^{\delta_1}&\ge|A|^{1+\delta_1}P_r^{-\delta_1}|G|^{\delta_1\varepsilon\delta_2/3-2\delta}\\&\ge|S|^{1+\delta_1}\,|G|^{\delta_1\varepsilon\delta_2/3-\delta_1\varepsilon_1-(4+6/\varepsilon)\delta}\ \ge\ |S|^{1+\delta_1}\,|G|^{\delta_1\varepsilon\delta_2/6-10\delta/\varepsilon},\end{align*}
since $\varepsilon_1=\varepsilon\delta_2/6$. Let $r=|\prod_3S|/|S|\ge1$. By the inequality $|\prod_kS|\le r^{k-2}|S|$ \cite[Lemma~2.2]{He}, the left-hand side is at most $|S|^{1+\delta_1}r^{2^{m+1}-2+10\delta_1}\le|S|^{1+\delta_1}r^{2k_0+6}$. Hence $r^{2k_0+6}\ge|G|^{\delta_1\varepsilon\delta_2/6-10\delta/\varepsilon}=|G|^{(2k_0+6)\delta}$ by the choice of $\delta$, that is $|\prod_3S|\ge|G|^{\delta}|S|$. \qed

\section{Proof of Theorem~\ref{gap} and Corollary~\ref{exp}}
\begin{lemma}[one fixed modulus]\label{fixed} Let $Q$ be square-free of positive degree and prime to $T(T+1)$, and $\beta$ an irreducible representation of $G_Q$ non-trivial on every factor. There are $\eta_Q>0$ and $C_Q$ such that $\|\sum_{w\in W_d}\beta(M_w)\|\le C_Q(1+\eta_Q)^{-d}F_d$ for every $d\ge1$.
\end{lemma}
\begin{proof} For real $\theta$ let $\mu_\theta=\sum_cz_0^{\deg c}e^{i\theta\deg c}\delta_{M_c}$ (reduced modulo $Q$) and $B_\theta=\beta(\mu_\theta)$, of norm $\le1$. Suppose $B_\theta v=\lambda v$ with $|\lambda|=1$ and $\|v\|=1$. Since $B_\theta v$ is a convex combination of the unit vectors $e^{i\theta\deg c}\beta(M_c)v$, strict convexity gives $\beta(M_c)v=\lambda e^{-i\theta\deg c}v$ for every letter $c$; hence $\beta(M_u^{-1}M_{u'})v=v$ whenever $u,u'$ are words with the same degree and the same number of letters. Let $N$ be the subgroup of $G_Q$ generated by these elements $M_u^{-1}M_{u'}$. The letters generate $G_Q$ \cite[Theorem~3, \S3.6]{D1} (a sub-semigroup of a finite group is a group); $N$ is normalised by every $M_c$ (as $M_c^{-1}M_u^{-1}M_{u'}M_c=M_{uc}^{-1}M_{u'c}$), hence normal. Modulo $N$ the three letters of degree $2$ have the same image, the two letters of degree $1$ have the same image, and $M_TM_{T^2}\equiv M_{T^2}M_T$; so $G_Q/N$ is abelian, hence trivial since $G_Q$ is perfect. Thus $v$ is fixed by $G_Q$, which is impossible because $\beta$ is irreducible and non-trivial. So the spectral radius of $B_\theta$ is $<1$ for every $\theta$: for each $\theta$ there is $n_\theta$ with $\|B_\theta^{n_\theta}\|<\frac12$, an open condition in $\theta$; by compactness finitely many $n_1,\dots,n_k$ suffice, and with $n=n_1\cdots n_k$ we get $\|B_\theta^n\|\le\frac12$ for all $\theta$ (each $B_\theta^n$ is a power of some $B_\theta^{n_j}$). With $\mathcal L(z)=z\sum_{\deg c=1}\beta(M_c)+z^2\sum_{\deg c=2}\beta(M_c)$ and $|z|=rz_0$, $r\ge1$, one has $\mathcal L(z)^{n'}=\sum_{s=n'}^{2n'}r^sA_s$ with $A_s$ a Fourier coefficient in $\theta$ of $B_\theta^{n'}$, for every $n'\ge1$. Since $\|B_\theta^{pn}\|\le2^{-p}$ for all $\theta$ and $p\ge1$, we may fix $p$ with $(pn+1)2^{-p}\le\frac14$; with $n'=pn$ this gives $\|\mathcal L(z)^{n'}\|\le r^{2n'}/4\le\frac12$ for $r\le1+\eta_Q$, $\eta_Q>0$ small; then $(I-\mathcal L(z))^{-1}=\bigl(\sum_{j<n'}\mathcal L(z)^j\bigr)\sum_{p'\ge0}\mathcal L(z)^{n'p'}$ is bounded on $|z|=(1+\eta_Q)z_0$ (as $\|\mathcal L(z)\|\le r^2$), and Cauchy's inequality applied to the coefficient of $z^d$ in $(I-\mathcal L(z))^{-1}$, which is $\sum_{w\in W_d}\beta(M_w)$, together with $z_0^{-d}\le\varphi_0F_d$, concludes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{gap}] Let $\varepsilon_0,C_0$ be the constants of the non-concentration theorem \cite[Theorem~1]{E}: for every proper $H<G_Q$, every $g$ and every $n\ge\log_2|G_Q|$, $\mu_Q^{(n)}(gH)\le C_0[G_Q:H]^{-\varepsilon_0}$. Put $\varepsilon=\min(\varepsilon_0,1/100)$, and let $\delta,C_T$ be given by Theorem~\ref{T} for $\varepsilon$ and $C_1=C_0$. Write $G=G_Q$ and $n_0=\lceil\log_2|G|\rceil$. By Lemma~\ref{fixed} it suffices to treat the $Q$ with $|G|$ larger than a constant $X$ depending only on these data: there are finitely many square-free $Q$ with $|G_Q|<X$.

\emph{Flattening.} The non-concentration hypothesis of Theorem~\ref{T} holds for $\mu_Q^{(n)}$, $n\ge n_0$, with exponent $\varepsilon\le\varepsilon_0$; with $H=\{1\}$, $\|\mu_Q^{(n_0)}\|_2^2\le\max_g\mu_Q^{(n_0)}(g)\le C_0|G|^{-\varepsilon_0}$. The norms $\|\mu_Q^{(n)}\|_2$ are non-increasing in $n$. As long as $\|\mu_Q^{(n)}\|_2>|G|^{-1/2+\varepsilon}$, Theorem~\ref{T} with $\mu=\nu=\mu_Q^{(n)}$ gives $\|\mu_Q^{(2n)}\|_2\le C_T\|\mu_Q^{(n)}\|_2^{1+\delta}\le\|\mu_Q^{(n)}\|_2^{1+\delta/2}$ for $|G|$ large, since $\|\mu_Q^{(n)}\|_2\le(C_0|G|^{-\varepsilon_0})^{1/2}$. After a bounded number $k$ of doublings ($k$ depending only on $\varepsilon_0$ and $\delta$), $\|\mu_Q^{(n_1)}\|_2\le|G|^{-1/2+\varepsilon}$ with $n_1=2^kn_0$.

\emph{Dimension.} $\beta=\bigotimes_P\beta_P$ with each $\beta_P$ non-trivial, so $\dim\beta\ge\prod_{P\mid Q}(|P|-1)$. One has $1-1/|P|\ge|P|^{-\varepsilon}$ except for finitely many $P$, each contributing a factor $\ge3/4$; and $\prod_{P\mid Q}|P|^3\ge|G|$. Hence $\dim\beta\ge c_\varepsilon|G|^{(1-\varepsilon)/3}\ge c_\varepsilon|G|^{1/3-\varepsilon}$ with $c_\varepsilon>0$ depending only on $\varepsilon$.

\emph{Spectral bound.} Let $\mu_\theta$ be as in the proof of Lemma~\ref{fixed}. Pointwise $|\mu_\theta^{(n)}|\le\mu_Q^{(n)}$, so $\|\mu_\theta^{(n)}\|_2\le\|\mu_Q^{(n)}\|_2$. By the Plancherel formula, for every function $f$ on $G$, $\|\beta(f)\|_{\mathrm{op}}^2\le\|\beta(f)\|_{\mathrm{HS}}^2\le|G|\,\|f\|_2^2/\dim\beta$. Therefore $\|\beta(\mu_\theta)^{n_1}\|\le(|G|^{2\varepsilon}/(c_\varepsilon|G|^{1/3-\varepsilon}))^{1/2}\le|G|^{-1/6+2\varepsilon}$ for all $\theta$ and $|G|$ large. With $\mathcal L(z)$ as in Lemma~\ref{fixed} and $|z|=rz_0$, $r\ge1$: $\|\mathcal L(z)^{n_1}\|\le(n_1+1)\,r^{2n_1}|G|^{-1/6+2\varepsilon}$. Choose $\eta>0$ with $2^{k+2}\log_2(1+\eta)\le1/40$; as $n_1\le2^{k+1}\log_2|G|$, for $r\le1+\eta$ one has $r^{2n_1}\le|G|^{1/40}$, so $\|\mathcal L(z)^{n_1}\|\le(n_1+1)|G|^{1/40-1/6+1/50}\le\frac12$ for $|G|$ large. As $\|\mathcal L(z)\|\le r^2(2z_0+4z_0^2)=r^2$, we get on $|z|=(1+\eta)z_0$
\[\|(I-\mathcal L(z))^{-1}\|\le2\sum_{j<n_1}\|\mathcal L(z)^j\|\le2n_1|G|^{1/40}\le|G|^{1/10}\]
for $|G|$ large. The sum $\sum_{w\in W_d}\beta(M_w)$ is the coefficient of $z^d$ in $(I-\mathcal L(z))^{-1}$; Cauchy's inequality on $|z|=(1+\eta)z_0$ and $z_0^{-d}\le\varphi_0F_d$ give the bound $\varphi_0|G|^{1/10}(1+\eta)^{-d}F_d$. Taking for $\eta$ the minimum of this value and of the $\eta_Q$ of Lemma~\ref{fixed} for the finitely many $Q$ with $|G_Q|<X$ (and all their $\beta$), and for $C$ the maximum of $\varphi_0$ and of the corresponding $C_Q$, proves the theorem.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{exp}] Let $\mathrm{Prim}(Q)$ be the set of row vectors $v=(v_1,v_2)$ modulo $Q$ whose coordinates generate the unit ideal; by the Chinese remainder theorem it is the product of the sets $V_P$ of non-zero row vectors modulo $P$, $P\mid Q$, and $G_Q$ acts on it on the right, factor by factor. The row vector $(1,0)M_w$ has first coordinate $K(w)$. Write $a/Q=c+\sum_{P\mid Q}b_P/P$ with $c\in A$ and $\deg b_P<\deg P$; since $a$ is prime to $Q$, $b_P\not\equiv0\pmod P$. As $\operatorname{res}(cv_1)=0$, $(-1)^{\operatorname{res}(av_1/Q)}=\prod_Pf_P(v)$ with $f_P(v)=(-1)^{\operatorname{res}(b_Pv_1/P)}$, a function of $v$ modulo $P$. On $V_P$ ($q=|P|$, $q^2-1$ elements), $v_1\mapsto\operatorname{res}(b_Pv_1/P)$ is a non-zero linear form on $A/P$, so for each of the $q$ values of $v_2$ the sum of $f_P$ over the vectors with $v_1\ne0$ is $-1$, while the $q-1$ vectors with $v_1=0$ contribute $1$ each; hence $\sum_{V_P}f_P=-1$, and $f_P=m_P+f_P^0$ with $m_P=-1/(q^2-1)$, $f_P^0$ of mean zero and $\|f_P^0\|_2\le\|f_P\|_2\le q$.

Expanding the product, $\prod_Pf_P=\sum_S\bigl(\prod_{P\notin S}m_P\bigr)\bigotimes_{P\in S}f_P^0$, the sum running over the sets $S$ of prime factors of $Q$. The term $S=\emptyset$ is the constant $\prod_Pm_P$ and contributes $F_d\prod_Pm_P$. For $S\ne\emptyset$, let $Q_S=\prod_{P\in S}P$ and $g_S=\bigotimes_{P\in S}f_P^0$, a function on $\mathrm{Prim}(Q_S)$ with $\|g_S\|_2\le|Q_S|$. The space $\bigotimes_{P\in S}\{\text{functions of mean zero on }V_P\}$ is invariant under $G_{Q_S}$ and is a sum of irreducible representations $\bigotimes_{P\in S}\beta_P$ with every $\beta_P$ non-trivial (the factor $\SL_2(A/P)$ acts transitively on $V_P$, so its only invariant functions there are the constants). Writing $R$ for the right action, $\sum_wg_S((1,0)M_w)$ is the value at $(1,0)$ of $\sum_wR(M_w)g_S$, hence is at most $\|\sum_wR(M_w)g_S\|_2\le C|G_{Q_S}|^{1/10}(1+\eta)^{-d}F_d\,|Q_S|\le C|Q_S|^{13/10}(1+\eta)^{-d}F_d$ by Theorem~\ref{gap} for $Q_S$. With $|m_P|\le\frac{16}{15}|P|^{-2}$, the error is at most
\[C(1+\eta)^{-d}F_d\prod_{P\mid Q}\Bigl(|P|^{13/10}+\tfrac{16}{15}|P|^{-2}\Bigr)\le C(1+\eta)^{-d}F_d\,|Q|^{13/10}\prod_{\deg P\ge2}\bigl(1+2|P|^{-33/10}\bigr),\]
and the last product converges, since there are at most $2^k$ irreducibles of degree $k$.
\end{proof}

\section{Numerical check}
Ancillary file: \texttt{verify\_stability.py} (pure Python, no arguments, a few seconds). It tests Lemma~\ref{stab} on $510$ maps $\mathbb Z/n\times\mathbb Z/2\to S_3$ ($n=6,12,18,24$) obtained by perturbing homomorphisms, $447$ of them with $0<\eta<1/6$: in every case the majority vote is a homomorphism, and the largest ratio of the disagreement to $\eta$ is $0.375$. This is a small-range illustration, not part of the proofs. Separately (program not in the archive), the main term of Corollary~\ref{exp} was compared with the exact sums, computed by dynamic programming over all words of degree $d\le30$, for $Q=P$ with $P\in\{T^2+T+1,\,T^3+T+1,\,T^4+T+1\}$ and for $Q=(T^2+T+1)(T^3+T+1)$, $(T^2+T+1)(T^4+T+1)$, $(T^3+T+1)(T^3+T^2+1)$: at $d=30$ the ratio of the sum to $F_d$ agrees with $\prod_{P\mid Q}(-1/(|P|^2-1))$ to within $3\cdot10^{-8}$ in every case.

\section{Scope}
Theorem~\ref{gap} concerns square-free moduli prime to $T(T+1)$. It says nothing about moduli with a square factor: for prime powers the uniform spectral gap remains open. It does not prove that every polynomial is a continuant of a word with letters of degree $1$ or $2$ (the conjecture of Mesirov and Sweet \cite{MS}), which remains open; see \cite{PP,D1,TP} for partial results. The constants are not explicit. Nothing in this note has been checked by a third party, and prior art has only been searched in a targeted way.


\begin{thebibliography}{99}
\bibitem{BB} O. Becker, E. Breuillard, Uniform expansion in finite groups of Lie type, arXiv:2608.00755.
\bibitem{BG} J. Bourgain, A. Gamburd, Uniform expansion bounds for Cayley graphs of $\SL_2(\F_p)$, Ann. of Math. (2) 167 (2008), 625--642.
\bibitem{Br} H. Bradford, Expansion, random walks and sieving in $\SL_2(\F_p[t])$, arXiv:1501.03199.
\bibitem{BGT} E. Breuillard, B. Green, T. Tao, Approximate subgroups of linear groups, Geom. Funct. Anal. 21 (2011); arXiv:1005.1881.
\bibitem{Go} W. T. Gowers, Quasirandom groups, Combin. Probab. Comput. 17 (2008), 363--387.
\bibitem{He} H. A. Helfgott, Growth and generation in $\SL_2(\mathbb Z/p\mathbb Z)$, Ann. of Math. (2) 167 (2008), 601--623.
\bibitem{Hup} B. Huppert, \emph{Endliche Gruppen I}, Springer, 1967.
\bibitem{LSG} B. Longo, A. Salehi Golsefidy, Towards super-approximation in positive characteristic, arXiv:1908.07014.
\bibitem{MS} J. P. Mesirov, M. M. Sweet, Continued fraction expansions of rational expressions with irreducible denominators in characteristic $2$, J. Number Theory 27 (1987), 144--148.
\bibitem{PP} D. Niedbala Giraudin, A positive proportion of polynomials over $\F_2$ are denominators of fractions with partial quotients of degree at most two, hexagon:2612.09677.
\bibitem{D1} D. Niedbala Giraudin, Almost every polynomial over $\F_2$ is the denominator of a fraction with partial quotients of degree at most two, hexagon:2612.10234.
\bibitem{E} D. Niedbala Giraudin, Escape from subgroups and a spectral gap modulo primes for the continued-fraction semigroup of $\SL_2(\F_2[T])$, hexagon:2612.10268.
\bibitem{TP} D. Niedbala Giraudin, A half-digit identity, affine alphabets, and the Mesirov--Sweet property for denominators with two prime factors, hexagon:2612.10503.
\bibitem{NP} N. Nikolov, L. Pyber, Product decompositions of quasirandom groups and a Jordan type theorem, J. Eur. Math. Soc. 13 (2011), 1063--1077.
\bibitem{PS} L. Pyber, E. Szab\'o, Growth in finite simple groups of Lie type, J. Amer. Math. Soc. 29 (2016), 95--146.
\bibitem{Tao} T. Tao, Product set estimates for non-commutative groups, Combinatorica 28 (2008), 547--594.
\bibitem{Va} P. P. Varj\'u, Expansion in $\SL_d(\mathcal O_K/I)$, $I$ square-free, J. Eur. Math. Soc. 14 (2012), 273--305; arXiv:1001.3664.
\end{thebibliography}
\end{document}